\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}

\newcommand{\spn}[1]{\langle #1\rangle}

\newcommand{\F}{\mathbb F}
\newcommand{\St}{\operatorname{St}}
\newcommand{\UT}{\operatorname{UT}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\ca}{\mathbf a}
\newcommand{\cc}{\mathbf c}
\newcommand{\cz}{\mathbf z}
\newcommand{\conj}[1]{{}^{#1}}

\title[The quasi-identities of finite groups]{A finitely presented group with the\\ quasi-identities of all finite groups}
\author{Chris Ozols}
\date{December 24, 2026}
\subjclass[2020]{20E10 (primary), 20E26, 20F05 (secondary)}
\keywords{quasi-identity, finitely presented group, residually finite group, Kourovka Notebook}

\begin{document}

\begin{abstract}
We construct a finitely presented residually finite group containing a copy of every finite group. Its quasi-identities are exactly those valid in all finite groups. This gives an affirmative answer to Problem 7.45 of the Kourovka Notebook, posed by D.~M. Smirnov. The answer has been checked in Lean~4. The proofs were found by AI systems, as described in Section~\ref{sec:provenance}.
\end{abstract}

\maketitle

\section{Introduction}

D.~M. Smirnov posed Problem 7.45 of the Kourovka Notebook~\cite{Kou}.
\begin{quote}
Does the $Q\hskip0.1ex $-theory of the class of all finite groups
(in the sense of 2.40) coincide with the $Q\hskip0.1ex
$-theory of a single finitely presented group?
\end{quote}
As in Problem 2.40(c) of~\cite{Kou}, the $Q$-theory of a class of groups is the set of quasi-identities valid in every group of the class. A quasi-identity is the universal closure of an implication
\[
 w_1=1\ \land\ \cdots\ \land\ w_r=1\quad\Longrightarrow\quad w=1
\]
where $r\ge0$ and the $w_i$ and $w$ are group words. We prove the following theorem.

\begin{theorem}\label{thm:main}
There is a finitely presented residually finite group $G$ containing an isomorphic copy of every finite group.
\end{theorem}

It follows that the answer is yes. If a quasi-identity fails in $G$ at a tuple $g$, take a finite quotient in which $w(g)$ remains nontrivial. All the $w_i$ still have value $1$ on the image of $g$, so the quasi-identity fails in the quotient. Conversely, a tuple witnessing failure in a finite group gives such a tuple in $G$ under any embedding.

For finite generation in place of finite presentation, B.~H. Neumann's groups already suffice. For a strictly increasing sequence of odd integers $n_i\ge5$, his group is generated by two elements, is residually finite and contains $\bigoplus_i A_{n_i}$, where $A_n$ is the alternating group of degree $n$ \cite[Propositions~2.2 and~2.3]{LL}. A finite group acts faithfully by even permutations on two copies of itself by left translation, and we can add fixed points.

We use the elementary group $E_5(\F_4[V])$ for a locally finite Heisenberg group $V$. The group algebras of finite subgroups of $V$ have matrix factors of unbounded size. These give the required permutation groups. By letting five copies of $V$ act by diagonal conjugation we can deduce the Steinberg relations from finitely many relations. We use G.~Baumslag's argument for commuting conjugates \cite[Lemma~4]{Bau} to present the acting group. To see that the Steinberg relations suffice we use I.~A. Rapinchuk's result on matrix rings~\cite{Rap}, stability for $K_2$ and a corollary of Matsumoto's theorem~\cite{Wei}.

\section{The group and its finite quotients}\label{sec:group}

We write $\conj g h=ghg^{-1}$ and $[g,h]=ghg^{-1}h^{-1}$. Put
\[
 R=\F_3[t,t^{-1},(1+t)^{-1}],\qquad V=\UT_3(R).
\]
We denote an upper unitriangular matrix by its entries $(r,s,b)$ in positions $12,23,13$, respectively. Thus
\begin{equation}\label{eq:V}
 (r,s,b)(r',s',b')=(r+r',s+s',b+b'+rs').
\end{equation}
Write $\ca(r),\cc(s),\cz(b)$ for the elements with just the indicated coordinate possibly nonzero. Then $\cz(b)$ is central and
\[
 [\ca(r),\cc(s)]=\cz(rs),\qquad (r,s,b)=\cc(s)\ca(r)\cz(b).
\]

Let $P=P_1\times P_2$, where $P_j$ is free abelian on $x_j,y_j$. Define $\chi_j\colon P\to R^\times$ by sending $x_j,y_j$ to $t,1+t$ and the other two generators to $1$. Let $P$ act on $V$ by
\[
 p(r,s,b)=(\chi_1(p)r,\chi_2(p)s,\chi_1(p)\chi_2(p)b).
\]
This gives automorphisms since the term $rs'$ in~\eqref{eq:V} is multiplied by $\chi_1(p)\chi_2(p)$. Put $a=\ca(1)$ and $c=\cc(1)$. Their $P$-translates generate $V$, since the monomials $t^m(1+t)^n$ with $m,n\in\Z$ span $R$ over $\F_3$ and $[\ca(r),c]=\cz(r)$.

Put $k=\F_4$ and $B=k[V]$. We use $v\in V$ also for the corresponding basis element of $B$. The action of $P$ extends by linearity to ring automorphisms of $B$. For an associative ring $T$ with identity, let $E_n(T)$ be the subgroup of $\GL_n(T)$ generated by $e_{ij}(b)=I+bE_{ij}$ for $i\ne j$ and $b\in T$, where $E_{ij}$ is a matrix unit. Set
\[
 D=V^5\rtimes P,\qquad G=E_5(B)\rtimes D.
\]
Here $P$ acts on all five copies of $V$ as above, and $v_i$ denotes $v$ in copy $i$. An element $(u,p)\in D$, with $u=(u^{(1)},\ldots,u^{(5)})$, acts on matrices by applying $p$ to the entries and then conjugating by $\operatorname{diag}(u^{(1)},\ldots,u^{(5)})$. This is an action since $p$ takes the diagonal for $u$ to the diagonal for $p(u)$. It preserves $E_5(B)$ since
\begin{equation}\label{eq:action}
 \conj{(u,p)}e_{ij}(b)=e_{ij}\big(u^{(i)}p(b)(u^{(j)})^{-1}\big).
\end{equation}

\begin{lemma}\label{lem:rf}
The group $G$ is residually finite.
\end{lemma}
\begin{proof}
For $\ell\ge1$ put $R_\ell=\F_3[t]/((t-1)^\ell)$. Both $t$ and $1+t$ are prime to $t-1$, so reduction gives a homomorphism $R\to R_\ell$. It is injective on any given finite subset for all sufficiently large $\ell$. Indeed, write each nonzero difference as $f(t)/(t^i(1+t)^j)$ with $f\in\F_3[t]$ and $i,j\ge0$. If $\ell>\deg f$ then $(t-1)^\ell$ does not divide $f$.

Let $V_\ell=\UT_3(R_\ell)$ and let $P_\ell$ be the image of $P$ in $\operatorname{Aut}(V_\ell)$ under the reduced action. The map $V\to V_\ell$ respects the action of $P$ and induces a ring map $B\to k[V_\ell]$. By~\eqref{eq:action} the maps on entries and on the acting group give a homomorphism
\[
 G\longrightarrow E_5(k[V_\ell])\rtimes (V_\ell^5\rtimes P_\ell)
\]
to a finite group. A nontrivial $P$-component can be detected separately by projecting to $P\cong\Z^4$ and reducing modulo a suitable integer. For an element $(g,(u,1))$, a nonzero coordinate of a triple in $u$ stays nonzero for large $\ell$. If $g\ne I$, take a nonzero entry of $g-I$. The finitely many distinct triples in its support remain distinct in $V_\ell$ for large $\ell$, so their linear combination stays nonzero. Thus every nonidentity element survives in some finite image.
\end{proof}

\section{Finite subgroups and the Steinberg relations}

Let $U,Z$ be finite-dimensional $\F_3$-subspaces of $R$ with $rs\in Z$ for $r,s\in U$. Then
\[
 F(U,Z)=\{(r,s,b):r,s\in U,\ b\in Z\}
\]
is a finite subgroup of $V$ by~\eqref{eq:V} and the inverse formula $(r,s,b)^{-1}=(-r,-s,rs-b)$. Every finite subset of $V$ lies in such a subgroup. Take $U$ spanned by the first two coordinates of its elements and $Z$ spanned by their third coordinates and the products of pairs of basis elements of $U$.

\begin{lemma}\label{lem:factors}
The algebra $k[F(U,Z)]$ is a finite product of full matrix algebras over $k$. For each $m\ge1$ there are $U,Z$ for which one factor is $M_{3^m}(k)$.
\end{lemma}
\begin{proof}
For any finite elementary abelian $3$-group $L$ there are $|L|$ characters $\lambda\colon L\to k^\times$, since $k^\times$ is cyclic of order three. In $k[L]$ put
\[
 f_\lambda=\frac1{|L|}\sum_{x\in L}\lambda(x)^{-1}x.
\]
The denominator is invertible in $k$. Changing the summation variable gives $x f_\lambda=\lambda(x)f_\lambda$ for $x\in L$, so $f_\lambda^2=f_\lambda$. If $\lambda\ne\mu$, choose $x$ with $\lambda(x)\ne\mu(x)$. Multiplication by $x$ on $f_\lambda f_\mu$ gives both scalars, so the product is zero. These nonzero orthogonal idempotents are linearly independent and hence form a basis. In particular $k[L]$ is a product of copies of $k$.

Write $F=F(U,Z)=L\rtimes A$ with
\[
 L=\{(0,s,b):s\in U,\ b\in Z\},\qquad A=\{\ca(r):r\in U\}.
\]
Both groups are elementary abelian and conjugation by $\ca(r)$ sends $(0,s,b)$ to $(0,s,b+rs)$. Thus $A$ permutes the idempotents $f_\lambda$ by conjugation, replacing $\lambda$ by $x\mapsto\lambda(g^{-1}xg)$ for $g\in A$.

In each orbit choose an idempotent $f$ and let $H$ be its stabilizer in $A$. Choose representatives $g_1,\ldots,g_d$ of $A/H$ and put $f_i=g_i f g_i^{-1}$. For $h\in H$ and $1\le i,j\le d$ put
\[
 b_{ij}(h)=g_i h f g_j^{-1}=f_i g_i h g_j^{-1}.
\]
The elements $f_\lambda g$ for all $\lambda$ and $g\in A$ form a basis of $k[F]$, since $F=LA$ with unique factors. For fixed $i$, the elements $g_i h g_j^{-1}$ run through $A$ exactly once as $h,j$ vary. Thus the $b_{ij}(h)$ over all orbits give this same basis. Since $b_{ij}(h)=f_i b_{ij}(h)f_j$, products between orbits vanish, as do $b_{ij}(h)b_{pq}(h')$ for $j\ne p$ in the same orbit. For $j=p$ the product is $b_{iq}(hh')$ because $h'$ commutes with $f$. Thus $b_{ij}(h)\mapsto h E_{ij}$ identifies the span for each orbit with a direct factor $M_d(k[H])$, which splits into copies of $M_d(k)$ by the first paragraph applied to $H$.

Take $U$ spanned by $1,t,\ldots,t^{m-1}$ and $Z$ by $1,t,\ldots,t^{2m-2}$. Let $\eta$ take the coefficient of $t^{m-1}$ on $Z$, and choose $\omega\in k^\times$ of order three. The character $\lambda(0,s,b)=\omega^{\eta(b)}$ has trivial stabilizer in $A$. Indeed, $\ca(r)$ fixes it exactly when $\eta(rs)=0$ for all $s\in U$, and taking $s=t^{m-1-i}$ reads off the coefficient of $t^i$ in $r$ for each $0\le i<m$. Hence $d=|A|=3^m$ for this orbit.
\end{proof}

For $n\ge3$ and an associative ring $T$ with identity, the Steinberg group $\St_n(T)$ has generators $X_{ij}(b)$ for $i\ne j$, $1\le i,j\le n$, $b\in T$, and relations for all $b,d\in T$ given by
\begin{equation}\label{eq:St}
\begin{aligned}
 X_{ij}(b)X_{ij}(d)&=X_{ij}(b+d),\\
 [X_{ij}(b),X_{h\ell}(d)]&=1 &&(j\ne h,\ i\ne\ell),\\
 [X_{ij}(b),X_{jh}(d)]&=X_{ih}(bd) &&(i,j,h\text{ distinct}).
\end{aligned}
\end{equation}
For elementary matrices the first two relations follow from $(bE_{ij})(dE_{h\ell})=\delta_{jh}bdE_{i\ell}$. For the third, put $u=bE_{ij}$ and $v=dE_{jh}$. Then $u^2=v^2=vu=0$, so
\[
 (I+u)(I+v)(I-u)(I-v)=I+uv=I+bdE_{ih}.
\]
Write $\pi_{n,T}\colon\St_n(T)\to E_n(T)$ for the epimorphism $X_{ij}(b)\mapsto e_{ij}(b)$ and $K_2(n,T)$ for its kernel.

\begin{lemma}\label{lem:St}
The map $\pi_{5,B}$ is an isomorphism, and $E_5(B)$ contains every finite group up to isomorphism.
\end{lemma}
\begin{proof}
By Rapinchuk~\cite[Proposition~2.1(b)]{Rap}, for a commutative finite-dimensional algebra $C$ over a field, $d\ge1$ and $n\ge3$, writing matrices in blocks gives isomorphisms
\[
 \St_n(M_d(C))\cong\St_{nd}(C),\qquad E_n(M_d(C))\cong E_{nd}(C)
\]
which intertwine the maps $\pi$. More precisely, $X_{ij}(bE_{pq})$ goes to $X_{(i-1)d+p,(j-1)d+q}(b)$ for $b\in C$ and $1\le p,q\le d$, and likewise for $e_{ij}$. We take $C=k$, of dimension one over itself, and $n=5$.

For a commutative Noetherian ring $T$ of Krull dimension $a$, the stabilization $K_2(s,T)\to K_2(T)$ is an isomorphism for $s\ge a+3$ \cite[Remark~III.5.5.2]{Wei}. The field $k$ is Noetherian of dimension zero and $5d\ge5$. Since $k$ is finite, \cite[Corollary~III.6.1.1]{Wei} gives
\[
 K_2(5,M_d(k))\cong K_2(5d,k)\cong K_2(k)=1.
\]

For a finite product $T=\prod T_\nu$, the group $E_5(T)$ is the product of the $E_5(T_\nu)$, since entries supported in one factor give its elementary generators. The same holds for $\St_5$ by~\eqref{eq:St}. Indeed, including coefficients supported in one factor defines a homomorphism, since it preserves sums and products. Generators from different factors commute by~\eqref{eq:St}, using zero cross products and interchanging the generators if necessary, except possibly at opposite positions. For $b$ supported in factor $\nu$ and $h\ne i,j$ write
\[
 X_{ij}(b)=[X_{ih}(b),X_{hj}(1_\nu)],
\]
where $1_\nu$ is the identity of that factor supported there. Both entries commute with $X_{ji}(d)$ for $d$ supported in any other factor. Thus the inclusions give a map from the product, inverse by additivity to the map given by the projections. These identifications respect $\pi$.

By Lemma~\ref{lem:factors}, $\pi_{5,k[F]}$ is therefore injective for each $F=F(U,Z)$. A word in the kernel of $\pi_{5,B}$ uses only finitely many coefficients, whose supports lie together in some such $F$. Its matrix over $k[F]$ is already the identity since $k[F]\subset B$. Thus the word is trivial in $\St_5(k[F])$. Applying the homomorphism $\St_5(k[F])\to\St_5(B)$ induced by inclusion of coefficients gives the same conclusion in $\St_5(B)$.

Finally, for each $d=3^m$ with $m\ge1$, Lemma~\ref{lem:factors} and the block isomorphism give
\[
 E_{5d}(k)\cong E_5(M_d(k))\ \le\ E_5(k[F])\ \le\ E_5(B)
\]
for a suitable $F$. The first inclusion uses identity matrices in the other factors. Since $k$ has characteristic two, $e_{ij}(1)e_{ji}(1)e_{ij}(1)$ interchanges coordinates $i$ and $j$. Thus all permutation matrices of degree $5d$ occur, since transpositions generate the symmetric group. Any finite group acts faithfully on itself by left translations, and we may add fixed points to reach such a degree.
\end{proof}

\section{A finite presentation of the acting group}

\begin{lemma}\label{lem:D}
The group $D$ is presented by $x_1,y_1,x_2,y_2$ and $a_i,c_i$ for $1\le i\le5$ with the following relations. The first four generators commute pairwise. With $z_i=[a_i,c_i]$, impose for $1\le i,j\le5$
\begin{equation}\label{eq:D}
\begin{aligned}
 &a_i^3=c_i^3=1,\qquad [x_2,a_i]=[y_2,a_i]=[x_1,c_i]=[y_1,c_i]=1,\\
 &\conj{y_1}a_i=a_i\cdot\conj{x_1}a_i,\qquad \conj{y_2}c_i=c_i\cdot\conj{x_2}c_i,\\
 &[a_i,a_j]=[a_i,\conj{x_1}a_j]=[c_i,c_j]=[c_i,\conj{x_2}c_j]=1,\\
 &[a_i,c_j]=1\qquad (i\ne j),\\
 &[z_i,a_j]=[z_i,c_j]=[z_i,x_1x_2^{-1}]=[z_i,y_1y_2^{-1}]=1.
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Let $H$ be the group so presented. The relations hold in $D$ by~\eqref{eq:V} and the action of $P$. In particular $x_1x_2^{-1}$ and $y_1y_2^{-1}$ act trivially on the third coordinate. Since the $P$-translates of $a,c$ generate $V$, we get an epimorphism $H\to D$. It identifies the subgroup on the four commuting letters with $P$.

In $H$ put
\[
 A=\spn{\conj p a_i:p\in P,\ 1\le i\le5},\qquad
 C=\spn{\conj p c_i:p\in P,\ 1\le i\le5}.
\]
We first show that $A$ is abelian, using the argument of \cite[Lemma~4]{Bau} for the polynomial $1+t$. Set $a_{i,r}=\conj{x_1^r}a_i$ for $r\in\Z$. By~\eqref{eq:D}, conjugating by powers of $x_1$ and interchanging the two entries, $a_{i,r}$ commutes with $a_{j,s}$ if $|r-s|\le1$. Suppose this holds for $|r-s|\le m$, where $m\ge1$. Conjugating $[a_{i,0},a_{j,m}]=1$ by $y_1$ gives
\[
 [a_{i,0}a_{i,1},a_{j,m}a_{j,m+1}]=1.
\]
Here $a_{i,1}$ commutes with both factors on the right and $a_{i,0}$ commutes with $a_{j,m}$. Canceling gives $[a_{i,0},a_{j,m+1}]=1$, which proves the induction by translation and interchange.

Thus $A_0=\spn{a_{i,r}:1\le i\le5,\ r\in\Z}$ is abelian of exponent dividing three. The relation for $y_1$ gives $\conj{y_1}A_0\le A_0$, and $P_2$ centralizes $A_0$. Hence $A$ is the increasing union of $\conj{y_1^{-h}}A_0$ for $h\ge0$, so is also abelian of exponent dividing three. Written additively it is an $\F_3[P_1]$-module. The relation $y_1=1+x_1$ holds on its generators $a_i$ and therefore on all their translates since $P$ is abelian. It makes $A$ a module over
\[
 \F_3[X^{\pm1},Y^{\pm1}]/(Y-1-X)\cong R,\qquad X\mapsto t,\quad Y\mapsto1+t.
\]
Indeed, eliminating $Y$ inverts both $X$ and $1+X$. Interchanging $a_i,c_i$ and the two pairs of acting letters gives the same conclusion for $C$. Let $\alpha_i(r)=r\cdot a_i$ and $\gamma_i(s)=s\cdot c_i$ in these modules. These maps from $R$ are additive, and
\[
 \conj p\alpha_i(r)=\alpha_i(\chi_1(p)r),\qquad
 \conj p\gamma_i(s)=\gamma_i(\chi_2(p)s).
\]

Put $W=\spn{A,C}$. For a monomial $q=t^m(1+t)^n$ write $q_\nu=x_\nu^m y_\nu^n$ for $\nu=1,2$. By the last line of~\eqref{eq:D}, $q_1q_2^{-1}=(x_1x_2^{-1})^m(y_1y_2^{-1})^n$ fixes $z_i$. It sends $a_j,c_j$ to $\alpha_j(q),\gamma_j(q^{-1})$. Conjugating $[z_i,a_j]=[z_i,c_j]=1$ by $q_1q_2^{-1}$ shows that $z_i$ centralizes $W$, since the monomials and their inverses each span $R$. All its $P$-conjugates do so as well since $P$ normalizes $W$.

For monomials $q,q'$ the two acting groups move the two entries independently, so
\[
 [\alpha_i(q),\gamma_j(q')]=\conj{q_1q'_2}[a_i,c_j].
\]
This is $1$ for $i\ne j$. For $i=j$ it is $\conj{q_1q'_1}z_i$, since $q'_1(q'_2)^{-1}$ fixes $z_i$. Thus the indicated generators commute modulo the center of $W$, so $[W,W]$ is central in $W$. The identities
\[
 [xy,z]=\conj x[y,z]\cdot[x,z],\qquad [x,yz]=[x,y]\cdot\conj y[x,z]
\]
now give additivity in both arguments on $A\times C$. Consequently $\zeta_i(b)=[\alpha_i(b),\gamma_i(1)]$ is additive with central image, and
\begin{equation}\label{eq:mixed}
 [\alpha_i(r),\gamma_j(s)]=
 \begin{cases}
 \zeta_i(rs)&i=j,\\
 1&i\ne j.
 \end{cases}
\end{equation}
Indeed, the diagonal value for monomials is $[\alpha_i(qq'),\gamma_i(1)]$, and both sides extend by additivity. Conjugating the definition of $\zeta_i$ and applying~\eqref{eq:mixed} gives $\conj p\zeta_i(b)=\zeta_i(\chi_1(p)\chi_2(p)b)$.

Now map the $i$th copy of $V$ to $H$ by
\[
 (r,s,b)_i\longmapsto\gamma_i(s)\alpha_i(r)\zeta_i(b).
\]
Moving $\alpha_i(r)$ past $\gamma_i(s')$ inserts the central factor $\zeta_i(rs')$, as required by~\eqref{eq:V}. These homomorphisms have commuting images for distinct copies by~\eqref{eq:mixed} and are $P$-equivariant. Together with $P\le H$ they give a homomorphism $D\to H$ inverse on the generators to $H\to D$.
\end{proof}

\section{A finite presentation of the whole group}

Let $S=E_5(k)$ and write $s_{ij}(\lambda)=e_{ij}(\lambda)$ in $S$. In this section all indices range from $1$ to $5$, and the two indices of an elementary matrix are always distinct.

\begin{proposition}\label{prop:G}
The group $G$ is the quotient of $S*D$ by the relations
\begin{equation}\label{eq:J}
 [P,S]=1,\qquad [v_h,s_{ij}(\lambda)]=1\ (h\ne i,j),\qquad
 [v_i v_j,s_{ij}(\lambda)]=1
\end{equation}
for $v=a,c$ and $\lambda\in k$. In particular $G$ is finitely presented.
\end{proposition}
\begin{proof}
Call the quotient $J$. It is finitely presented by Lemma~\ref{lem:D} and the multiplication table of the finite group $S$, since $[P,S]=1$ needs only the four generators of $P$. The relations hold in $G$ by~\eqref{eq:action}, since $P$ fixes $k$ and $v\lambda v^{-1}=\lambda$ in $B$. Thus we have a homomorphism $J\to G$ which embeds both $S$ and $D$. It is onto, since $\conj{v_i}e_{ij}(\lambda)=e_{ij}(\lambda v)$ for all $v\in V$, and sums of these coefficients give all of $B$.

In $J$ the relations~\eqref{eq:J} hold for every $v\in V$. Indeed, $v\mapsto v_h$ and $v\mapsto v_i v_j$ are $P$-equivariant homomorphisms, since different copies of $V$ commute. Also $P$ centralizes $S$, and the $P$-translates of $a,c$ generate $V$. We may therefore put
\begin{equation}\label{eq:Y}
 Y_{ij}(\lambda v)=\conj{v_i}s_{ij}(\lambda)=\conj{v_j^{-1}}s_{ij}(\lambda).
\end{equation}
The equality follows since $v_jv_i=v_i v_j$ centralizes $s_{ij}(\lambda)$. For $\lambda=0$ both expressions are $1$. The first expression gives left multiplication by $u$ under conjugation by $u_i$, and the second gives right multiplication by $u^{-1}$ under conjugation by $u_j$, since $u_jv_j^{-1}=((vu^{-1})^{-1})_j$. Thus for $u,v\in V$ and $p\in P$ we have
\begin{equation}\label{eq:conj}
\begin{aligned}
 \conj{u_i}Y_{ij}(\lambda v)&=Y_{ij}(\lambda uv),&
 \conj{u_j}Y_{ij}(\lambda v)&=Y_{ij}(\lambda vu^{-1}),\\
 \conj{u_h}Y_{ij}(\lambda v)&=Y_{ij}(\lambda v)\quad(h\ne i,j),&
 \conj p Y_{ij}(\lambda v)&=Y_{ij}(\lambda p(v)).
\end{aligned}
\end{equation}
The second line uses the commutations in~\eqref{eq:J} and the action in $D$.

We derive~\eqref{eq:St} for the $Y_{ij}$. First consider coefficients $\lambda v,\mu w$ with $\lambda,\mu\in k$ and $v,w\in V$. For two different positions in the commuting relation, conjugate the corresponding commutation in $S$ by the element in the last column of the table. Different letters in each row stand for distinct indices.
\[
\begin{array}{ccc}
 \text{First position}&\text{Second position}&\text{Conjugating element}\\ \hline
 ij&h\ell&v_i w_h\\
 ij&ih&v_j^{-1}w_h^{-1}\\
 ij&hj&v_i w_h
\end{array}
\]
In each row the two factors commute and each fixes the other constant matrix. By~\eqref{eq:Y} they give the required coefficients. For distinct $i,j,h$, conjugate the relation $[s_{ij}(\lambda),s_{jh}(\mu)]=s_{ih}(\lambda\mu)$ by $v_i w_h^{-1}$. This gives
\begin{equation}\label{eq:chain}
 [Y_{ij}(\lambda v),Y_{jh}(\mu w)]
 =\conj{v_i w_h^{-1}}s_{ih}(\lambda\mu)
 =\conj{v_i w_i}s_{ih}(\lambda\mu)
 =Y_{ih}(\lambda\mu\,vw).
\end{equation}
In the middle equality we applied~\eqref{eq:Y} to $w_h^{-1}$ before conjugating by $v_i$. Finally, $Y_{ij}(\lambda v)$ commutes with $Y_{ij}(\mu w)$, since the latter equals $[Y_{ih}(1),Y_{hj}(\mu w)]$ by~\eqref{eq:chain} and the former commutes with both entries by the last two rows of the table.

For $b=\sum_v\lambda_v v\in B$ put
\[
 Y_{ij}(b)=\prod_{v\in\operatorname{supp}(b)}Y_{ij}(\lambda_v v).
\]
The factors commute, and for fixed $v$ additivity in $\lambda$ follows by conjugation from $S$. Thus this definition is additive in $b$. The commuting relations hold for products.

In~\eqref{eq:chain} each commutator in position $ih$ commutes with all the factors in positions $ij$ and $jh$. Hence for $d=\sum_w\mu_w w$ the commutator of the products is the product of the pairwise commutators,
\[
 [Y_{ij}(b),Y_{jh}(d)]
 =\prod_{v,w}Y_{ih}(\lambda_v\mu_w\,vw)
 =Y_{ih}(bd),
\]
where the product runs over the two supports. This proves all of~\eqref{eq:St}.

Lemma~\ref{lem:St} now gives a homomorphism $E_5(B)\to J$ sending $e_{ij}(b)$ to $Y_{ij}(b)$. By~\eqref{eq:conj} extended to products, it respects the action~\eqref{eq:action}, so it combines with $D\to J$ to give a homomorphism $G\to J$. The composites fix $D$ and all elementary generators in $G$, and $D$ and the generators $s_{ij}(\lambda)$ of $S$ in $J$. Thus the two maps are inverse.
\end{proof}

Lemmas~\ref{lem:rf} and~\ref{lem:St} and Proposition~\ref{prop:G} prove Theorem~\ref{thm:main}.

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
Theorem~\ref{thm:main} and the answer to Problem 7.45 have been checked in Lean~4 (version 4.35.0) with Mathlib (commit \texttt{56a00585}). The formal statement has no hypotheses. It specifies the group $G$ of Section~\ref{sec:group} with its actions. It asserts that $G$ is finitely presented and residually finite, that every finite group embeds in $G$, and that a quasi-identity is valid in $G$ if and only if it is valid in all finite groups. The proof uses only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

The formal proof follows the same plan but differs in several steps. It does not assume the cited results on matrix rings and $K_2$. Instead it proves by elimination on matrices over finite fields of characteristic two that the Steinberg relations suffice. It proves residual finiteness by mapping $R$ to finite fields. It proves finite presentability by a criterion that does not produce explicit relations. Thus the presentations in Lemma~\ref{lem:D} and Proposition~\ref{prop:G} have not been formalized, and neither has the explicit matrix factor in Lemma~\ref{lem:factors}. The files are available at \url{https://coldharvest.io/run/170}.

\subsection*{Use of AI}
The mathematics in this paper was produced by AI systems, as follows.
\begin{itemize}
\item Claude Opus 5.6 (Anthropic) wrote an outline with the group $G$, its finite presentation and the steps of the proof.
\item GPT-6.3 Astra (OpenAI), given that outline, wrote and criticized the proof in \href{https://coldharvest.io/run/170}{run 170} of ColdHarvest, a public record of AI attempts on open problems. The outline and the proof are both on the page of that run.
\item GPT-6.3 Astra wrote the Lean proof. In separate sessions, the same model compared the formal statement with the problem.
\item GPT-6.3 Astra drafted the text of this paper from those sources. Claude Opus 5.6 checked the draft and also compared the formal statement with the problem.
\end{itemize}
The author built ColdHarvest and directed the work. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
B.~H. Neumann's construction gives the finitely generated version, as explained in the introduction. We use the account in Levit and Lubotzky~\cite{LL}. Baumslag and Miller~\cite[Theorem~C]{BM} proved that none of the infinite groups in that family is finitely presented. We found no earlier answer to Problem 7.45 in searches through December 24, 2026, but those searches were not exhaustive. The edition of the Kourovka Notebook dated December 14, 2026 lists the problem without a solution. We would be glad to hear of any work that we missed.

\end{document}